\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=23mm,bottom=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,enumitem}
\usepackage{newtxtext,newtxmath,microtype}
\definecolor{ink}{HTML}{155664}
\definecolor{lightink}{HTML}{48666F}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdfauthor={Wentao Meng (contributor)},pdftitle={Sharp thresholds for overestimating the one-sided Kolmogorov distance}}
\usepackage{titlesec}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{0.8em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{0.7em}{}
\titlespacing*{\section}{0pt}{1.6ex plus 0.4ex}{.85ex}
\titlespacing*{\subsection}{0pt}{1.3ex plus 0.4ex}{.6ex}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}

\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\atanh}{\operatorname{atanh}}

\DeclareMathOperator{\Cov}{Cov}
\newcommand{\hg}{\widehat\Delta}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\Ga}{\overline\Phi}
\begin{document}
\noindent{\small\color{lightink} PROBABILITY \quad / \quad PREPRINT \hfill 15 December 2026}\par
\vspace{.6em}
{\noindent\LARGE\bfseries Sharp thresholds for overestimating the one-sided Kolmogorov distance\par}
\smallskip
\noindent{\large Wentao Meng}\quad{\small Contributor \quad\href{https://orcid.org/0009-0009-7776-1266}{ORCID 0009-0009-7776-1266}}\par
\noindent{\color{ink}\rule{\linewidth}{.65pt}}\par
\noindent\textbf{Abstract.} We optimize the probability of overestimating the one-sided Kolmogorov distance over pairs of arbitrary distributions. For equal sample sizes $k$, with the error scaled by $\sqrt{k/2}$, the bound $\exp(-2x^2)$ holds at and above $\sqrt{3/2}$ except at the endpoint for $k=3$. At every smaller fixed positive threshold it fails for all sufficiently large $k$. The analogous asymptotic cutoff is $1/2$ for every nondegenerate limiting sample fraction. We give an exact finite recurrence, a local expansion at the limiting cutoff, and comparisons for two-sided errors and underestimation.

\smallskip
\noindent{\small\color{lightink}\textbf{Provenance.} This work was produced primarily with OpenAI Codex, which developed the argument, wrote the checks and prepared the manuscript. The contributor directed the work and has checked and understood parts of it. No independent external review or formal verification is claimed.}\par

\section{Two different critical values}
Let $F_m,G_n$ be empirical distribution functions from independent samples drawn respectively from $F,G$ on the real line. The laws may have atoms and may vary with the sample sizes. Write
\[
 N=m+n,\quad \omega=mn/N,\quad \alpha=n/N,\quad \beta=m/N,\quad
 \Delta^+=\sup_t(F(t)-G(t)),\quad \Delta=\sup_t|F(t)-G(t)|.
\]
Use hats for the empirical versions. Our main object, for $x>0$, is
\[
 U_{m,n}(x)=\sup_{F,G}\Pp_{F,G}\{\sqrt\omega\,(\hg^+-\Delta^+)\ge x\}.
\]
The supremum over populations is taken separately at each sample size. All tails include equality at the threshold.

\begin{theorem}\label{equal}
For $x\ge\sqrt{3/2}$,
\begin{equation}\label{ineq}
 U_{k,k}(x)\le\ee^{-2x^2}
\end{equation}
except for $k=3,\ x=\sqrt{3/2}$, where $U_{3,3}=1/20>\ee^{-3}$. For fixed $0<x<\sqrt{3/2}$, \eqref{ineq} fails for every sufficiently large $k$, even for two uniform laws shifted by less than $1/k$.
\end{theorem}
\begin{theorem}\label{limit}
Let $m,n\to\infty$ with $\alpha\to a\in[0,1]$. If $0<a<1$, the limit of $U_{m,n}(x)$ equals $\ee^{-2x^2}$ for $x\ge1/2$ and is strictly larger for $0<x<1/2$. At $a=0,1$ the limit is $\ee^{-2x^2}$ for every $x>0$.
\end{theorem}
Thus throughout $1/2\le x<\sqrt{3/2}$ with equal sample sizes the finite-sample envelope eventually approaches its limit from above.

The shifted uniforms and limiting bridge representations used below come from the theory of approximate stochastic order. See \'Alvarez-Esteban et al.\ \cite{aeso}, equation (17), Propositions 3.2, 3.3 and 3.6, and equations (45)--(46), with the direction reversed. We give the reductions for clarity and optimize over the unknown distance, including at the finite-sample lattice scale. Underwood and Paillusson \cite{under} give bounds for distances between differing underlying distributions. Our finite cutoff concerns one-sided overestimation. We give two-sided limiting comparisons separately.

\section{Exact reduction}
Let $A_m,B_n$ be independent empirical distribution functions of standard uniform samples. Define
\[
 T_\delta=\sup_{0\le v\le1-\delta}\{A_m(v+\delta)-B_n(v)\},\qquad 0\le\delta\le1.
\]
Whenever $\Delta^+\le\delta$, the law of $\hg^+$ is stochastically bounded above by that of $T_\delta$. Indeed the quantile construction gives $F_m(t)=A_m(F(t))$ and $G_n(t)=B_n(G(t))$ simultaneously in $t$ almost surely. Take $v=\min(G(t),1-\delta)$, so $F(t)\le v+\delta$, $G(t)\ge v$. Uniform laws on $[0,1]$ and $[\delta,1+\delta]$ attain the bound, with $\Delta^+=\delta$, since their common interval traces the entire comparison path. This also shows stochastic monotonicity in $\delta$.

For $0<s\le1$ let $\mathcal A=\{i/m-j/n:0\le i\le m,\,0\le j\le n\}$. Then
\begin{equation}\label{lattice}
 U_{m,n}(\sqrt\omega\,s)=\max_{d\in\mathcal A,\ d\ge s}\Pp(T_{d-s}\ge d).
\end{equation}
For any $\delta\le1-s$ first round $\delta+s$ up to the next admissible $d$, leaving the event unchanged. Then increase $\delta$ to $d-s$, which cannot decrease its probability. For $s>1$ the tail vanishes.

Let $a,b$ be the outer sample counts, respectively to the left and right of the common interval. They are independent binomials with sizes $m,n$ and success probability $\delta$. Conditional on them all interleavings on the common interval are equally likely. Count paths from $(a,0)$ to $(m,n-b)$ with unit coordinate increments. Write $C_a(i,j)$ for the count staying strictly below $i/m-j/n=d$. Start with the indicator of $a/m<d$ at $(a,0)$. Elsewhere sum the left and lower neighbors and multiply by the indicator of $i/m-j/n<d$, setting counts outside the rectangle to zero. Multiplying the conditional counts by the two binomial masses divided by the number of interleavings yields
\begin{align}
 \Pp(T_\delta\ge d)&=\binom Nm^{-1}\sum_{a=0}^m\sum_{b=0}^n
 \binom{N}{a+b}\binom{a+b}{a}\delta^{a+b}(1-\delta)^{N-a-b}\notag\\
 &\qquad\qquad\times\left[\binom{N-a-b}{m-a}-C_a(m,n-b)\right].\label{rec}
\end{align}
Endpoint expressions are taken by continuity. These computations are rational for rational $s$. For example at $(m,n,s)=(3,7,1/4)$ the common continuous law gives $77/120$, whereas the maximum is $8439228592027771/11847870667816960$ at $\delta=1/28$. At $(1,4,4/5)$ take $\delta=1/5$. The first observation must precede all four of the other sample, an event of probability
$\delta+\int_\delta^1(1+\delta-t)^4\dd t=6249/15625>\exp(-128/125)$.

\section{Reflection at equal sample sizes}
Let $m=n=k$, $1\le h\le k$ integer and $0\le\delta<h/k$. Define
\[
 R_{k,h}(\delta)=\frac{\binom{2k}{k-h}}{\binom{2k}k}(1-\delta)^{k-h}(1+\delta)^{k+h}.
\]
\begin{lemma}\label{reflect}
For $W\sim\Bin(k+h,\delta/(1+\delta))$,
\begin{equation}\label{sandwich}
 R_{k,h}(\delta)\{1-2\Pp(W\ge h)\}\le\Pp(T_\delta\ge h/k)\le R_{k,h}(\delta).
\end{equation}
\end{lemma}
\begin{proof}
The path in the common interval moves by $\pm1$ from height $a$ to $b$ in $2k-a-b$ steps. For $a,b<h$, reflecting after the first hit of $h$ changes the endpoint to $2h-b$. Every path to that new endpoint crosses $h$ and has $k-h$ down steps. Its count is $\binom{2k-a-b}{k-h}$. Including the weight in \eqref{rec} gives the contribution
\[
 w_{ab}=\frac{(k!)^2\delta^{a+b}(1-\delta)^{2k-a-b}}{(k-h)!\,a!\,b!\,(k+h-a-b)!}.
\]
Extend the expression to nonnegative $a,b$ with $a+b\le k+h$ and set it to zero elsewhere. Its sum is $R_{k,h}$ by the multinomial formula. Dividing by that sum gives the law of the first two counts of $k+h$ trials with probabilities $\delta/(1+\delta),\delta/(1+\delta),(1-\delta)/(1+\delta)$. Retain only $a,b<h$ and use a union bound to obtain the lower estimate.

For the upper estimate the extended terms need not dominate individually. Write $p_j=\binom kj\delta^j(1-\delta)^{k-j}$, with $\delta>0$ for now. For $0\le a<h\le b\le k$,
\[
 w_{ab}/(p_a p_b)=\frac{(k-a)!(k-b)!}{(k-h)!(k+h-a-b)!}\ge1
\]
by log convexity of the factorial, since the two denominator arguments lie between the numerator arguments and their sums agree. For $h\le a\le k$, sum the entire extended row:
\[
 \frac{\sum_b w_{ab}}{p_a}
 =\frac{k!(k-a)!}{(k-h)!(k+h-a)!}(1-\delta)^{a-h}
 =\frac{\Pp\{\Bin(k,\delta)=h\}}{\Pp\{\Bin(k+h-a,\delta)=h\}}\ge1 .
\]
The mass at $h$ increases with the number of trials $t$ for $h\le t\le k$, since the ratio from $t-1$ to $t$ is $t(1-\delta)/(t-h)$ and $t\delta\le h$. Each such row contributes exactly $p_a$ to the true tail. This proves the upper inequality, including $\delta=0$ by continuity.
\end{proof}
For $s=h/k-\delta$, $h-\E W=ks/(1+\delta)$, so
\begin{equation}\label{tail}
 \Pp(W\ge h)\le\exp\!\left(-\frac{(ks)^2}{2h(1+\delta)^2}\right).
\end{equation}
Indeed the usual exponential bound with mean $\mu$ gives $\exp[-h\log(h/\mu)+h-\mu]$, and $-\log(1-v)\ge v+v^2/2$ for $0\le v<1$.

\section{The finite cutoff}
By \eqref{lattice} take $s=\sqrt{2/k}\,x\le1$ and $d=h/k=\delta+s$. Extend $h$ to real values and put
\begin{align*}
 A_k(h)&=\log\Gamma(k+1+h)+\log\Gamma(k+1-h)-2\log\Gamma(k+1),\\
 \ell_k(\delta,s)&=-A_k(kd)+k(1-d)\log(1-\delta)+k(1+d)\log(1+\delta).
\end{align*}
The second expression extends $\log R_{k,h}(\delta)$.

\subsection{Monotonicity at fixed error}
Suppose $ks^2\ge3$, so $k\ge3$. From the logarithmic derivative of the gamma function,
\[
 A'_k(h)=\sum_{j=k+1}^\infty\left(\frac1{j-h}-\frac1{j+h}\right)
 \ge2\atanh\frac{h}{k+3/4}.
\]
In fact the summand $f(j)$ is decreasing and convex for $j>h>0$. The sum is at least $\int_{k+1}^\infty f(v)\dd v+f(k+1)/2$ by the trapezoidal rule. Since $f(k+3/4)/f(k+1)=((k+1)^2-h^2)/((k+3/4)^2-h^2)<2$ for $h\le k$, this covers the integral starting from $k+3/4$.

Write $z=s/(1-\delta^2)$ and $t=\tanh z$. We claim
\[
 \atanh\frac{\delta+s}{1+3/(4k)}\ge\atanh\delta+z.
\]
After taking hyperbolic tangents it suffices that
$3/(4k)\le\{s(1-t/z)+\delta st\}/(\delta+t)$.
The left side is at most $s^2/4$. The right side is at least $s^2/4$ precisely when
\[
 \coth z-1/z-s/4+\delta(1-(s/4)\coth z)\ge0.
\]
Now $\coth z-1/z$ increases because $\sinh z>z$. For $0<s\le1$ the power series give
$\coth s-1/s\ge s/(3\sinh 1)>s/4$, and $s\coth s\le1+s\le2$. Use $z\ge s$ to finish the claim. Thus
\[
 k^{-1}\partial_\delta\ell_k=-A'_k(kd)+2\atanh\delta+2s/(1-\delta^2)\le0 .
\]

\subsection{The real gamma ratio}
For $k\ge5$ we prove $A_k(ks)\ge ks^2$. Termwise integration gives
$A_k(h)=\sum_{j=1}^\infty h^{2j}j^{-1}\sum_{i=k+1}^\infty i^{-2j}$.
Consequently $A_k(h)/h^2$ increases, so take $h^2=3k$. For integers $v\ge2$,
\[
 \sum_{i=k+1}^\infty i^{-v}\ge k^{1-v}
 \left(\frac1{v-1}-\frac1{2k}+\frac{v}{12k^2}-\frac{v(v+1)(v+2)}{720k^4}\right).
\]
Multiply $1/(\ee^t-1)\ge 1/t-1/2+t/12-t^3/720$ by $t^{v-1}\ee^{-kt}/(v-1)!$ and integrate. To check the pointwise inequality, multiply the difference by $720t(\ee^t-1)$. Coefficients through degree six vanish. For $j\ge7$ the coefficient times $j!$ is $(j-3)(j-5)(j-6)(j+8)\ge0$.
Using the first seven terms gives, with $z=1/k$,
\begin{align*}
 \frac{A_k(\sqrt{3k})}{3}-1
 &\ge-1+\sum_{j=1}^7\frac{3^{j-1}z^{j-1}}j
 \left(\frac1{2j-1}-\frac z2+\frac{2jz^2}{12}
 -\frac{(2j)(2j+1)(2j+2)z^4}{720}\right)\\
 &=\frac{\sum_{i=0}^8 b_i(k-5)^i}{120120\,k^{10}},
\end{align*}
where the coefficients in ascending order are
\[
 \begin{array}{rrrrr}38396495&397012918&422605141&216388520&63417127\\
 11351158&1238237&75790&2002&\end{array}
\]
and all are positive. Combine monotonicity with Lemma~\ref{reflect} to get \eqref{ineq}.
For $k=4$ only $h=4$ is possible. The derivative of $\log R_{4,4}(\delta)+4(1-\delta)^2$ is $8\delta^2/(1+\delta)$. At the largest $\delta=1-\sqrt{3/4}<3/20$, $R_{4,4}(\delta)<(23/20)^8/70<1/21<\ee^{-3}$. For $k=3$ only $s=1,\delta=0$ remains, giving $1/20>\ee^{-3}$. For $k=1,2$ the threshold is unreachable.

\subsection{Strict failure below the cutoff}
Fix $0<x<\sqrt{3/2}$, put $\lambda=2x^2$ and $s=\sqrt{\lambda/k}$. Let $h=\lceil ks\rceil$ and $\delta=h/k-s\in[0,1/k)$. For large $k$ we have $h\le k$. The series for $A_k$ or Stirling's expansion gives
\[
 A_k(h)=h^2/k-h^2/(2k^2)+h^4/(6k^3)+O_x(k^{-2}).
\]
The first sum uses the trapezoidal approximation through $O(k^{-3})$, the second the integral comparison, and the remaining terms are $O(h^6 k^{-5})$. The weighted logarithms sum to $2h\delta-k\delta^2+O_x(k^{-5/2})$. Hence
\begin{equation}\label{small}
 \log R_{k,h}(\delta)+\lambda=\lambda(3-\lambda)/(6k)+O_x(k^{-3/2}).
\end{equation}
The relative loss in \eqref{sandwich} is at most $2\exp(-c_x\sqrt k)$ by \eqref{tail}. The leading term is positive, proving Theorem~\ref{equal}.\hfill$\square$

\section{Limiting optimization}
Let $B_1,B_2$ be independent standard Brownian bridges and put
\[
 M_{\delta,a}=\sup_{0\le v\le1-\delta}
 \{\sqrt a\,B_1(v+\delta)-\sqrt{1-a}\,B_2(v)\}.
\]
This is the process supremum of \cite[eq.~(17)]{aeso}. For every $\delta_{m,n}\to\delta$, $\alpha\to a$, the uniform empirical process limit and the parametrization $v=(1-\delta_{m,n})t$ on $[0,1]$ give
$\sqrt\omega(T_{\delta_{m,n}}-\delta_{m,n})\Rightarrow M_{\delta,a}$.
The endpoint representation below shows absence of atoms at positive thresholds. Take converging subsequences of optimizing shifts, and conversely test any fixed shift, to get
\begin{equation}\label{opt}
 \lim U_{m,n}(x)=\max_{0\le\delta\le1}\Pp(M_{\delta,a}\ge x).
\end{equation}

For $\delta<1$, $L=1-\delta$, conditioning the bridges on their endpoints as in \cite[eqs.~(45)--(46)]{aeso} gives
\[
 M_{\delta,a}\ \overset{\rm d}=\ 
 \max_{0\le t\le1}\{(1-t)X+tY+\sqrt L\,B(t)\},
\]
with $X,Y$ independent centered Gaussians of variances $a\delta L,(1-a)\delta L$ and $B$ an independent standard bridge. Given $X,Y$, the crossing probability is one if $\max(X,Y)\ge x$, and $W(X,Y)=\exp[-2(x-X)(x-Y)/L]$ otherwise, by reflection. At $\delta=1$ the supremum is zero.

\begin{lemma}\label{gauss}
For $b=4a(1-a)$, $D=1-b\delta^2$ and $\delta<1$,
\[
 \Pp(M_{\delta,a}\ge x)\le \E W(X,Y)=D^{-1/2}\exp(-2x^2/D).
\]
\end{lemma}
\begin{proof}
If both endpoints are below $x$ the integrands coincide. With just one above, $W\ge1$. With both above, $W<1$. Reflect the latter region by $X\mapsto2x-X$. The normal density does not decrease since $x>0$, and $W$ is replaced by $1/W$. The excess on the image compensates the deficit by $1/w-1\ge1-w$ for $0<w<1$. With a deterministic zero endpoint no compensation is needed.
Multiplying the Gaussian density by $W$ gives a quadratic form with matrix and linear term
\[
 L^{-1}\begin{pmatrix}(a\delta)^{-1}&2\\2&((1-a)\delta)^{-1}\end{pmatrix},
 \qquad (2x/L)\binom11 .
\]
The determinant is $D/(a(1-a)\delta^2 L^2)>0$. Completing the square gives the expectation. Degenerate cases follow directly in one dimension.
\end{proof}

For $x\ge1/2$, $\sqrt z\exp(-2x^2z)$ decreases on $z\ge1$. Use $z=1/D$ and attain equality at $\delta=0$. For $a=0,1$ we always have $D=1$ and the conclusion holds for every $x>0$.

For $0<a<1$ and $0<x<1/2$ normalize the density multiplied by $W$. Under this law $X$ has mean $2a\delta x\{1-2(1-a)\delta\}/D$ and variance $a\delta L/D$, and the same holds for $Y$ with $a$ replaced by $1-a$. Retaining only the region with both endpoints below $x$ therefore costs at most a relative $O_{a,x}(\exp(-c_{a,x}/\delta))$ as $\delta\downarrow0$, with $c_{a,x}>0$. Hence
\[
 \Pp(M_{\delta,a}\ge x)=
 \ee^{-2x^2}\left[1+\tfrac b2(1-4x^2)\delta^2+O_{a,x}(\delta^4)\right].
\]
The positive quadratic coefficient proves Theorem~\ref{limit}.\hfill$\square$

More precisely, let $\eta=1-4x^2\downarrow0$ with $0<a<1$ fixed. The upper bound in Lemma~\ref{gauss} is maximized at $\delta=\sqrt{\eta/b}$ for small $\eta$. The Gaussian estimate just used is uniform near $x=1/2$, so
\[
 0\le\frac{\ee^{-1/2}}{2x}-\max_\delta\Pp(M_{\delta,a}\ge x)
 \le C_a\exp(-c_a/\sqrt\eta).
\]
In particular the excess over the common-law limit is asymptotic to $\ee^{-1/2}\eta^2/4$.

\section{Finite-size correction at the limiting cutoff}
Write $\lambda=2x^2$, $s=\sqrt{\lambda/k}$ and $E_k(\lambda)=\log U_{k,k}(\sqrt{\lambda/2})+\lambda$. Write $v_+=\max(v,0)$.
\begin{theorem}
Uniformly on compact subsets of $(1/2,\infty)$,
\begin{equation}\label{super}
 E_k(\lambda)=\frac{\lambda}k\left[\frac12-\frac{\lambda}6+
       \frac{(1-2\lambda/3)_+^2}{4(\lambda-1/2)}\right]+O(k^{-3/2}).
\end{equation}
If $\lambda=1/2+c k^{-1/3}$ then uniformly for $c$ in bounded sets,
\begin{equation}\label{critical}
 k^{2/3}E_k(\lambda)=\max_{y\ge0}\left\{-\frac{y^4}{4}-cy^2+\frac{\sqrt2}{3}y\right\}+o(1).
\end{equation}
In particular $E_k(1/2)\sim\frac34(\sqrt2/3)^{4/3}k^{-2/3}$.
\end{theorem}
\begin{proof}
In both regimes the optimal $\delta$ in \eqref{lattice} tends uniformly to zero. Otherwise along a subsequence it has a positive limit with $\lambda\to\lambda_0\ge1/2$. The bridge limit and the strict comparison in Lemma~\ref{gauss} give a limiting probability below $\ee^{-\lambda_0}$, which is achievable in the limit by the common law. The same reasoning handles moving thresholds by continuity.

For $d=h/k=\delta+s\le1/2$, Stirling's expansion gives
\begin{equation}\label{local}
 J:=\log R_{k,h}(\delta)+\lambda
 =-\tfrac12\log(1-d^2)-2k\int_\delta^d(d-t)\frac{t^2}{1-t^2}\dd t+O(d^2/k+k^{-3}).
\end{equation}
Indeed the first terms of $A_k(kd)$ are $k\{(1-d)\log(1-d)+(1+d)\log(1+d)\}$ and $\frac12\log(1-d^2)$, followed by $d^2/[6k(1-d^2)]+O(k^{-3})$. Subtracting the weighted logarithms and $ks^2$ from the first term yields the integral, as can be checked by differentiation in its lower limit at fixed $d$. Expand $t^2/(1-t^2)$ through $t^4$. The second-degree term contributes $\lambda(\delta^2+2\delta s/3+s^2/6)$ to the integral with its factor $2k$. The fourth-degree contribution is $\lambda\delta^4+O(\delta^3s+s^4)$. Thus uniformly for bounded $\lambda$,
\begin{align}
 J&=-(\lambda-1/2)\delta^2+(1-2\lambda/3)\delta s+(1/2-\lambda/6)s^2\notag\\
 &\quad +(1/4-\lambda)\delta^4+O(\delta^3s+s^4+d^6+d^2/k+k^{-3}).\label{expand}
\end{align}

Rounding $ks$ upwards as in \eqref{small} gives $E_k\ge-C/k$ uniformly in the two regimes. On the stated compact subsets, if $\delta/s\to\infty$ along a sequence of maximizing shifts then \eqref{expand} gives $E_k\le J\le-c_0\delta^2$ with $c_0>0$, a contradiction. Thus $\delta=O(s)$. Maximize the quadratic in $z=\delta/s$ on $z\ge0$ to get $z_*=(1-2\lambda/3)_+/(2\lambda-1)$. It is uniformly bounded. Rounding $s(1+z_*)$ up to the lattice of step $1/k$ changes $J$ by $O(k^{-3/2})$. The relative reflection error is $O(\exp(-c_1\sqrt k))$ by \eqref{tail}. This proves \eqref{super}.

In the critical regime $\delta=O(k^{-1/6})$ at any maximum. Otherwise along a subsequence $\delta k^{1/6}\to\infty$ and the negative quartic dominates, giving $J\le-\delta^4/8$, again impossible. For bounded $y=k^{1/6}\delta$,
$k^{2/3}J=-y^4/4-cy^2+(\sqrt2/3)y+o(1)$.
The unique maximizing point is the positive solution of $y^3+2cy=\sqrt2/3$, bounded above and away from zero for bounded $c$. Rounding $d$ upward changes $y$ by $O(k^{-5/6})$. Since $h=O(k^{5/6})$, the loss in \eqref{tail} is $O(\exp(-c_2 k^{1/6}))$. This proves \eqref{critical}.
\end{proof}

\paragraph{A modified exponent.}
For the proposed comparison with $\exp[-2k\log(1+1/k)x^2]$, subtract $\lambda/(2k)+O(k^{-2})$ in \eqref{super}. At fixed $\lambda>1/2$ the modified inequality eventually fails below $\lambda_*=(3\sqrt{17}-9)/4$ and holds above it. At equality let $z=z_*$ and round $ks(1+z)$ to the nearest integer $h$ with error $e$, $|e|\le1/2$. The first derivative of the quadratic vanishes. Keeping the full fourth-degree integral and the Stirling correction in \eqref{local} yields at $\lambda=\lambda_*$
\begin{align*}
 &\log R_{k,h}(\delta)+\lambda k\log(1+1/k)\\
 &\quad=\frac1{k^2}\left[\frac{\lambda^2(1+z)^4}4
 -\lambda^3\left(z^4+\tfrac43z^3+z^2+\tfrac25z+\tfrac1{15}\right)\right.\\
 &\hspace{24mm}\left.{}-\frac{\lambda(1+z)^2}6+\frac\lambda3-(\lambda-1/2)e^2\right]+O(k^{-5/2}).
\end{align*}
Using $0.842<\lambda<0.843$, $0.640<z<0.641$ at the adverse endpoints bounds the bracket below by $0.34$. The reflection loss is exponentially small, so equality also gives eventual failure.

\section{Two-sided errors and underestimation}
For a standard bridge $B$ put $K(x)=\Pp(\|B\|_\infty\ge x)=2\sum_{j\ge1}(-1)^{j-1}\exp(-2j^2x^2)$ for $x>0$.
\begin{theorem}
For $m,n\to\infty$ without any ratio assumption,
\begin{align*}
 \lim_{m,n\to\infty}\sup_{F,G}\Pp_{F,G}(\sqrt\omega\,|\hg-\Delta|\ge x)&=K(x),\\
 \lim_{m,n\to\infty}\sup_{F,G}\Pp_{F,G}(\sqrt\omega\,\|(F_m-F)-(G_n-G)\|_\infty\ge x)&=K(x).
\end{align*}
If $\alpha$ stays away from zero and one and $\Delta\ge\delta_0>0$ is imposed, both upper limits are strictly less than $K(x)$.
\end{theorem}
\begin{proof}
The absolute error is bounded by the norm in the second display. Under the quantile representation the scaled process inside that norm is uniformly approximated in probability by
$Z(t)=\sqrt\alpha B_1(F(t))-\sqrt\beta B_2(G(t))$, with an error independent of the chosen laws. A quantitative coupling is given below. Put $u=\alpha F+\beta G$ and $g=\sqrt{\alpha\beta}(F-G)$. Monotonicity gives
\[
 \Cov(Z(t),Z(t'))=\min(u(t),u(t'))-u(t)u(t')-g(t)g(t').
\]
Adding $\xi g$ for an independent standard normal $\xi$ thus gives the law of $B(u(t))$. By Anderson's inequality \cite{anderson}, any fixed translation decreases or preserves centered symmetric rectangle probabilities on finite grids. Singular covariances follow by adding vanishing Gaussian noise at positive thresholds. Use increasing rational grids and right continuity, then approximate open balls from within, to obtain
\[
 \Pp(\|Z\|_\infty\ge x)\le\Pp(\|Z+\xi g\|_\infty\ge x)\le K(x).
\]
Continuity of $K$ gives both upper bounds. Common continuous laws give equality in the limit.

For strictness take a uniform $c>0$ with $\|g\|_\infty>c$. Write $H(y)=\Pp(\|Z+yg\|_\infty<x)$. Then $H(y)\le H(0)$ and $\E H(\xi)\ge1-K(x)>0$. At a point with $|g(t)|>c$ the variance of $Z(t)$ is at most $1/4$. For $|y|\ge(x+A)/c$ this gives $H(y)\le\Ga(2A)$, with $\Ga$ the standard normal upper tail. Choose $A$ so this is at most $(1-K(x))/2$. Hence
\[
 H(0)\ge 1-K(x)+\tfrac12(1-K(x))\Pp(|\xi|\ge(x+A)/c).
\]
This argument retains a uniform positive margin at thresholds sufficiently close to $x$ from below.
\end{proof}

\paragraph{Underestimation.}
For $\delta=\Delta^+\ge s>0$ let $X_p,Y_p$ be independent binomials with parameters $(m,p+\delta),(n,p)$. Then
\[
 \sup_{\Delta^+=\delta}\Pp(\Delta^+-\hg^+\ge s)
 =\max_{0\le p\le1-\delta}\Pp(X_p/m-Y_p/n\le\delta-s).
\]
Take a sequence of points where $F-G\to\delta$ and a subsequence with $G\to p$. Underestimation requires the displayed empirical inequality at every point, and the binomial probability is continuous in its parameters at a fixed threshold. Two-point laws on $\{0,1\}$ with masses $p+\delta,p$ at zero attain the bound. For the two-sided distance take the absolute difference and allow both directions, equivalent by complementing the two Bernoulli variables. For $\delta<s$ the probability is zero.

For any fixed $x>0$, both worst lower tails, for $\sqrt\omega(\Delta^+-\hg^+)$ and for $\sqrt\omega(\Delta-\hg)$ at $x$, converge to $\Ga(2x)$. Indeed the centered binomial difference scaled by $\sqrt\omega$ has variance at most $1/4$. On subsequences where this variance converges to a positive number use the triangular array central limit theorem (the largest summand tends to zero). At variance tending to zero use Chebyshev's inequality. For the lower bound choose $\delta=\omega^{-1/4}$, $p=(1-\delta)/2$. The scaled variance tends to $1/4$ and the opposite boundary for the two-sided statistic recedes to infinity.

\paragraph{Growing thresholds.}
By the uniform empirical process coupling of Koml\'os, Major and Tusn\'ady \cite{kmt}, for $v>0$ the two standardized uniform processes can be coupled with their bridges with total uniform error at most
\[
 r=C\left((\log(2m)+v)/\sqrt m+(\log(2n)+v)/\sqrt n\right)
\]
except on a set of probability at most $C\ee^{-cv}$ for absolute positive $C,c$. Thus for $x>r$ the upper bounds for two-sided absolute error and one-sided overestimation are respectively $K(x-r)$ and $\max_\delta\Pp(M_{\delta,\alpha}\ge x-r)$, plus $C\ee^{-cv}$. Common continuous populations give lower bounds $K(x+r)$ and $\ee^{-2(x+r)^2}$ minus the same error.

Let $l=\min(m,n)$, $x\to\infty$, $x=o(l^{1/6})$. With $v=C_1(x^2+\log l)$ for large $C_1$, we have $xr=o(1)$ and failure probability $o(\ee^{-2x^2}/x)$. Lemma~\ref{gauss} and the Kolmogorov series now give
\[
 U_{m,n}(x)\sim\ee^{-2x^2},\qquad
 \sup_{F,G}\Pp(\sqrt\omega|\hg-\Delta|\ge x)\sim2\ee^{-2x^2}.
\]
Both worst lower tails are asymptotic to $\Ga(2x)$ by the same coupling at the maximizing population point. For the lower comparison take $\delta=2x/\sqrt\omega$, $p=(1-\delta)/2$. The variance is $(1-\delta^2)/4$, $x^2\delta^2=o(1)$, and the opposite tail costs at most $\Ga(2(3x-r))+C\ee^{-cv}$, negligible by the normal tail asymptotic.

\paragraph{Checks.}
From \texttt{anc/}, run \texttt{python -B shift\_tail.py 3 7 1/4} to evaluate \eqref{lattice}. Run \texttt{python -B shift\_exact.py} for direct enumeration of 1,125 lattice tails, 600 equal-size comparisons and verification of the nine integer coefficients. Compare with \texttt{shift\_exact.json}. These diagnostics use Python 3.10 or later and its standard library.

\end{document}